\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.89in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A False Inequality in Riemann’s Proof of the One-Shock Case},pdfauthor={C. M. Hong},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}

\newcommand{\dd}{\mathrm d}

\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Riemann's one-shock argument]{A False Inequality in Riemann's\\ Proof of the One-Shock Case}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026}
\thanks{Paper and Lean archive at \url{https://doi.org/10.5281/zenodo.25696987}}
\newcommand{\leanarchive}{The Lean archive is available with the Zenodo record at \url{https://doi.org/10.5281/zenodo.25696987}.}
\begin{document}
\begin{abstract}
For every pressure law with positive, continuous, nondecreasing derivative and every pair of distinct positive densities, we prove that a squared inequality in Riemann's 1860 treatment of the one-shock case fails on a nontrivial interval of admissible velocity differences. We determine this interval exactly and give a sharp lower bound for the ratio of its endpoints.  We verify our mathematical results in Lean.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{The exact range of failure}
Following Riemann \cite[\S6, pp.~55--56]{R}, write
$b=\rho_1>a=\rho_2>0$ and $d=u_1-u_2$. Let the pressure $p\in C^1(0,\infty)$ have positive, nondecreasing derivative. Put $c=\sqrt{p'}$, $f'(x)=c(x)/x$ and
\begin{equation}\label{AH}
 A=f(b)-f(a)=\int_a^b\frac{c(x)}x\,\dd x,\qquad
 H=\sqrt{\frac{(b-a)(p(b)-p(a))}{ab}}.
\end{equation}
On p.~55 the two-shock conditions are $d>0$, $d^2>H^2$, and the no-shock conditions are $d<0$, $d^2\ge A^2$. Excluding both cases leaves $-A<d\le H$. On p.~56 Riemann writes (brackets abbreviate formulas)
\par\smallskip
{\small\leftskip=1em\rightskip=1em\noindent
“In der That ist dann, wenn $\rho_1>\rho_2$, $2(r_1-r_2)$ oder $f(\rho_1)-f(\rho_2)+u_1-u_2$ positiv,\\
--- weil $(u_1-u_2)^2<(f(\rho_1)-f(\rho_2))^2$ ---, und zugleich $\le f(\rho_1)-f(\rho_2)+[H]$,\\
--- weil $(u_1-u_2)^2\le[H^2]$\,\ldots”\par}
\smallskip\noindent
In our notation, “Indeed, when $b>a$, $2(r_1-r_2)$, or $A+d$, is positive because $d^2<A^2$, and at most $A+H$ because $d^2\le H^2$.”
\begin{theorem}
For $-A<d\le H$, the bound $d^2<A^2$ fails exactly on $[A,H]$. Moreover,
\begin{equation}\label{sharp}
 \frac HA\ge \frac{b-a}{\sqrt{ab}\log(b/a)}>1 .
\end{equation}
Equality in the first comparison holds exactly when $c$ is constant on $[a,b]$.
\end{theorem}
\begin{proof}
Put $T=b-a$ and $J=\log(b/a)$. Since $c$ is nondecreasing and $1/x$ decreasing, the reversed Chebyshev integral inequality and Cauchy--Schwarz give
\[
 \frac AJ\le \frac1T\int_a^b c(x)\,\dd x\le
 \sqrt{\frac{p(b)-p(a)}{T}} .
\]
This gives the first bound in \eqref{sharp}. Equality in Cauchy--Schwarz forces $c$ to be constant by continuity, and a constant attains both bounds in the chain above. Strict Cauchy--Schwarz for $1$ and $1/x$ gives $J^2<T(1/a-1/b)$. Since $d>-A$, we have $d^2\ge A^2$ exactly when $d\ge A$.
\end{proof}
\subhead{The two comparisons}
Since $2r=f(\rho)+u$ and $2s=f(\rho)-u$, we have $2(r_1-r_2)=A+d$ and $2(s_1-s_2)=A-d$. Thus $d^2<A^2$ asserts both $r_1>r_2$ and $s_1>s_2$. The second fails on $[A,H]$.

Riemann's one-shock conclusion is correct. He needs only $r_1>r_2$. The first \emph{weil} is valid if tacitly restricted to $d<0$, since $A+d>0$ is immediate for $d\ge0$. The second \emph{weil} is sound, since $-A<d\le H$ and $A<H$ give $d^2\le H^2$.
\newpage
\section{The repair and an example}
Let $F(q)$ be the sum of the two terms in \eqref{AH} with $b$ replaced by $q$. The integral and both factors of $(p(q)-p(a))(1/a-1/q)$ increase continuously from zero. Thus $F(a)=0<A+d\le F(b)$ gives a unique solution $q\in(a,b]$ of $F(q)=A+d$ \cite[\S5, (3)]{R}, with $q=b$ exactly when $d=H$. For $-A<d<H$ we have $a<q<b$. Thus a left rarefaction and a right shock persist on both sides of $d=A$.

\subhead{Where monotonicity enters}
For $p\in C^1$ with $p'>0$, Cauchy--Schwarz gives $A^2\le(p(b)-p(a))(1/a-1/b)=H^2$. Equality holds exactly for $c(x)=k/x$, or $p(x)=C-k^2/x$ on $[a,b]$, $k>0$. This shifted Chaplygin law has decreasing derivative. Riemann's assumption excludes it and yields \eqref{sharp}.

\subhead{An interior counterexample}
Take $p(x)=x$, \mbox{$(\rho_1,u_1)=(4,7/10)$} and \mbox{$(\rho_2,u_2)=(1,-7/10)$}. Then $A=\log4<d=7/5<H=3/2$, since $e^{7/10}$ exceeds its cubic Taylor sum $12013/6000>2$. Set~$\theta=\sqrt q$. Now $1<q<4$ and \cite[\S7, III]{R} gives
\[
 2\log\theta+\theta-\theta^{-1}=\log4+7/5,\quad
 v=u_2+\theta-\theta^{-1},\quad w=u_2+\theta .
\]
Here $v$ is the intermediate velocity and $w$ the shock speed. Since $\log q+v=\log4+u_1$ and $1<\theta<2$, we have $u_1-1<v-1<0$. Also $w=v+1/\theta$, so $0<u_2+1<w<v+1$. The mass and momentum jumps are
\[
 w(q-1)=qv-u_2,\qquad w(qv-u_2)=qv^2+q-(u_2^2+1).
\]

\subhead{Historical scope}
The first inequality recurs in \cite[p.~167]{W} and \cite[p.~156]{E}. Betti \cite[p.~5]{B} studies smooth flow. The 1861 review \cite[pp.~129--130]{C} omits the step. For wave curves see \cite[\S\S80--81]{CF}, \cite[\S9.3]{D} and \cite[Fig.~3]{V}. H\"older \cite[\S1]{Ho} describes his 1941 study \cite{H} as a geometric reinterpretation of Riemann's equations. We have not seen the full texts of \cite{H} or Lax's commentary \cite{L}, quoted in \cite[p.~40]{P}.

\smallskip\noindent{\footnotesize\textbf{Formal verification.} \leanarchive\ Lean 4.37.1 takes Riemann's stated case conditions on p.~55 as its starting point. The reading of the German and the general PDE theory lie outside the formalization.\par}
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.\par}

\end{document}